\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\E}{\mathbb E}

\newcommand{\TV}{\operatorname{TV}}

\allowdisplaybreaks[2]
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\title[Product discrimination and testing profiles]{Cubic bounds for product discrimination and relative approximation of testing curves}
\hypersetup{pdftitle={Cubic bounds for product discrimination and relative approximation of testing curves},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
The total variation of two product measures differs from the mean absolute value of the sum of their midpoint scores by at most a constant times the cube of this mean. The exponent is sharp. The same estimate holds for products of quantum states in trace norm and parallel products of channels in diamond norm. We prove that the tensor coefficient of degree $k$ is at most $(C D/\sqrt k)^k$, where $D$ is the norm of the first coefficient. The dependence on $k$ is optimal up to the absolute constant in the base. In particular an additive bounded-score test attains the optimal classical advantage with relative error of order the squared advantage, uniformly in the number of coordinates. For finite rational products a deterministic polynomial algorithm constructs one compressed experiment preserving both testing curves and every convex divergence simultaneously to relative accuracy. A single compression uses order $\epsilon^{-1/2}$ intervals up to a bit-length factor, with a matching precision exponent.
\end{abstract}
\maketitle

\section{Midpoint scores}

For pairs of probability measures $P_i,Q_i$ on arbitrary measurable spaces, let $M_i=(P_i+Q_i)/2$, $u_i=d(P_i-Q_i)/d(P_i+Q_i)$ and $M=\bigotimes_i M_i$. Write $P=\bigotimes_i P_i$, $Q=\bigotimes_i Q_i$ and
\[
 S=\sum_{i=1}^n u_i(X_i),\qquad D=\E_M|S|.
\]
Each score is in $[-1,1]$, including on the singular parts. For an event $A$, the testing advantage is $P(A)-Q(A)$. Its maximum is $\TV(P,Q)$.

\begin{theorem}\label{classical}
Put $A=\{S>0\}$. If $eD<1$, then
\begin{align*}
 |\TV(P,Q)-D| &\le \frac{(9/2)D^3}{1-e^2D^2},\\
 \TV(P,Q)-P(A)+Q(A) &\le \frac{9D^3}{1-e^2D^2}.
\end{align*}
Uniformly in all finite products, $\TV(P,Q)\to0$ if and only if $D\to0$. Neither cubic order can be improved, even on three binary coordinates.
\end{theorem}

Avital, Kontorovich, Vershynin and Zou \cite{AKVZ} introduce the midpoint scores in this comparison. Their constant-factor formula for arbitrary products uses a square function. In the proof they estimate the error of linearization by $O(\rho^{3/2})$ for $\rho=\sum_i\E_M u_i^2\le1$. The distinction matters for rare signals. For a single score taking the values $1,-1,0$ with probabilities $p/2,p/2,1-p$, one has $\rho=D=p$. The first bound above controls the remainder directly in the first absolute moment. The optimal test may use the log likelihood ratio, which need not even be finite. The bounded-score alternative can be used without a uniform bound on likelihood ratios.

He, Myrisiotis, Nie and Wan \cite{H} approximate trace distance of product states within a universal constant by a tractable convex surrogate. Our result concerns the tensor expansion, including channels with entangled input. The first-order norm in that result can itself be a large optimization problem.

\section{The tensor inequality}

Use pairs $P_i,Q_i$ of probability measures, density matrices or finite-dimensional quantum channels, respectively. For the three settings let $\|\cdot\|$ denote the total variation \emph{norm} (total mass of the variation), trace norm or diamond norm. In all cases set $M_i=(P_i+Q_i)/2$, $H_i=(P_i-Q_i)/2$. Define
\[
 \bigotimes_{i=1}^n(M_i+tH_i)=\sum_{k=0}^n t^k T_k,\qquad
 D=\|T_1\|,\quad \delta=\frac12\left\|\bigotimes_i P_i-\bigotimes_i Q_i\right\|.
\]
For measures the density of $T_1$ with respect to $M$ is $S$, so both definitions of $D$ agree.

\begin{theorem}\label{tensor}
For $k\ge1$ we have
\begin{equation}\label{degree}
 \|T_k\|\le\frac{k^k}{k!}D^k\min\{1,(12/k)^{k/2}\}.
\end{equation}
For every $k$ there are binary experiments with arbitrarily small positive $D$ and $\|T_k\|\ge(D/\sqrt k)^k$. In all three settings,
\[
 \tfrac1{10}\min\{D,1\}\le\delta\le 5\min\{D,1\}.
\]
For $eD<1$ the first estimate in Theorem~\ref{classical} holds with $\delta$ in place of $\TV(P,Q)$. After retaining degrees through $2r-1$ the error in the odd part is at most
\[
 \left\|\tfrac12\left(\bigotimes_i P_i-\bigotimes_i Q_i\right)
                  -\sum_{j=1}^{r}T_{2j-1}\right\|
 \le \frac{a^{2r+1}}{1-a^2},
 \quad a=\frac{e\sqrt{12}D}{\sqrt{2r+1}}<1.
\]
\end{theorem}

For channels we use the completely bounded trace norm
$\|\Lambda\|_\diamond=\sup_{m,X\ne0}\|(\Lambda\otimes I_m)X\|_1/\|X\|_1$, where $I_m$ is the identity channel. For Hermiticity-preserving maps the supremum may be taken over input states. Indeed replacing $X$ by the Hermitian off-diagonal dilation with blocks $X,X^*$ doubles both norms, and the Jordan decomposition reduces Hermitian inputs to states. Channels therefore have norm one. The norm is multiplicative under tensor products by applying maps successively with auxiliaries and then testing on product inputs. These properties also hold in the two other cases.

For a block $B\subseteq[n]$, let $T_1(B)$ be its first coefficient and $D_B=\|T_1(B)\|$, with zero for the empty block. Discarding complementary outputs, using fixed inputs there for channels, leaves $T_1(B)$ because $H_i$ has zero mass or trace output. Hence $D_B\le D$.

\begin{lemma}\label{blocks}
For any partition into blocks $B_j$, $\sum_j D_{B_j}^2\le12D^2$.
\end{lemma}
\begin{proof}
Test each block separately. For channels choose an input state including an auxiliary which approaches the norm of $T_1(B_j)$. The zeroth output is a state and the derivative is traceless Hermitian. Measuring the sign of the derivative gives a binary outcome $X_j\in\{-1,1\}$ whose mean at zero is $m_j$ and whose mean derivative approaches $D_{B_j}$. For states the same measurement suffices, and for measures use a Hahn decomposition. Denote the realized derivatives by $b_j$.

Recode $X_j$ as a random sign with conditional mean $(X_j-m_j)/2$. At zero the signs are independent and fair, with derivative of the $j$th mean equal to $b_j/2$. The measured derivative then has density $\sum_j b_j\epsilon_j/2$ relative to uniform signs $\epsilon_j$. A measurement cannot increase the norm, by the variational formula for the trace norm or the triangle inequality for measures. Therefore
\[
 D\ge\tfrac12\E\left|\sum_j b_j\epsilon_j\right|
 \ge\frac1{2\sqrt3}\Big(\sum_j b_j^2\Big)^{1/2}.
\]
The second estimate follows by interpolation since the fourth moment is at most three times the squared second moment. Pass to the supremum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tensor}]
Color each index independently and uniformly with one of $k$ colors, obtaining blocks $B_j$. Restore the original tensor order after multiplying. A term with $k$ marked indices appears precisely when the marks have different colors. Thus
\[
 \frac{k!}{k^k}T_k=\E\bigotimes_{j=1}^k T_1(B_j).
\]
Bound the norm by $\prod_j D_{B_j}$ inside the expectation. The trivial block bound and the geometric mean applied to Lemma~\ref{blocks} give \eqref{degree}. For the converse take $k$ independent uniform signs under $M$ with scores $s\epsilon_j$, $0<s\le1$. Here $\|T_k\|=s^k$ and $D\le s\sqrt{k}$.

The ratio of successive coefficients $k^k/k!$ is $(1+1/k)^k\le e$. Summing over odd degrees from three gives the cubic bound. The second estimate in \eqref{degree} and $k!\ge(k/e)^k$ give the stated higher-order tail.

Replacing each coordinate by $M_i$ independently with probability $1-t$ gives endpoint experiments with parameter $\pm t$, $0\le t\le1$. Their distance is at most $\delta$, since each fixed replacement discards the indicated coordinates and tensors with a unit-norm factor. For channels this assertion follows directly from the complementary input and output operation above applied to the endpoint difference. Use $t=\min\{1,1/(5D)\}$ when $D>0$. The cubic estimate gives $\delta\ge tD/2$, proving the lower bound. For $D\le1/5$ the same cubic estimate gives $\delta\le2D$, and otherwise $\delta\le1$. The case $D=0$ follows from \eqref{degree}.
\end{proof}

\section{Tests and sharpness}

\begin{proof}[Proof of Theorem~\ref{classical}]
Write $(dP-dQ)/(2dM)=S+R$, where this notation means the density of $(P-Q)/2$. The proof above bounds $\E_M|R|$ by the cubic error. Since $\E_M S=0$ and $\E_M R=0$, the advantage of the sign test differs from $D$ by at most $\E_M|R|$. This proves both inequalities.

For three equal scores $s\epsilon_i$, $D=3s/2$ and
$\TV(P,Q)=3s/2-s^3/2$, by enumerating the sign patterns. To see sharpness for testing, take scores $s\epsilon_1,s\epsilon_2,(2s-s^3)\epsilon_3$ with $0<s<1/2$. On $(+,+,-)$ the linear sum is $s^3$ and the full odd density is $-s^3+s^5$. The opposite pattern reverses the signs. Each has midpoint probability $1/8$, so these two errors cost $(s^3-s^5)/2$ in advantage, while $D\le4s$.
\end{proof}

For any $0\le t\le1$, the linear optimizer remains the same after simultaneous attenuation by $t$. More generally a linear functional of dual norm at most one which is within $\eta$ of optimizing $T_1$ is within
\[
 t\eta+\frac{9(tD)^3}{1-e^2(tD)^2}
\]
of optimizing the odd part at $t$, provided $etD<1$. This follows by applying the norm bound twice. Thus a measurement or discrimination strategy chosen at first order admits a certificate over a whole interval of signal strengths.

\subsection*{Finite alphabets}
Suppose the scores take values on $h\mathbb Z$ with $h>0$. Multiply the Laurent polynomials $\sum_x M_i(x)z^{u_i(x)/h}$ and sum the resulting coefficients with weights $h|j|$ at exponent $j$. This evaluates $D$. More generally, rounding each score to the nearest grid point changes the estimate by at most $nh/2$ under the midpoint coupling. One may use the resulting upper endpoint for $D$ in the increasing cubic error bound. The companion implements rational arithmetic and also computes the sign-test advantage by two further convolutions under $P$ and $Q$.

\section{Relative compression at every testing threshold}

The finite classical case admits a further approach that also resolves small advantages away from equal testing costs. Write an experiment as a list of pairs $(p_i,q_i)$ with both columns probability vectors. Its testing curve is
\[
 H(t)=\sum_i(p_i-tq_i)_+,\qquad 0\le t<\infty.
\]
The reverse curve interchanges the two columns. Feng, Liu and Liu \cite{FLL} approximate total variation by compressing likelihood ratios. Doroshenko et al.\ \cite{DG} discretize privacy loss distributions through their testing curves. We choose intervals adaptively, controlling the relative loss even on the tails.

\begin{theorem}\label{profile-algorithm}
Given $n$ finite rational experiments of total binary input length $B$ and $0<\epsilon<1$, one can deterministically coarsen their product to
$O((B+1)\sqrt{n/\epsilon})$ outcomes in time polynomial in $B$ and $1/\epsilon$ for rational tolerance, including its encoding length. Both compressed testing curves lie between $1-\epsilon$ times their original values and their original values at every threshold. The same comparison holds for every convex $f$-divergence simultaneously. Even for a single experiment, some testing curves require $\Omega(\epsilon^{-1/2})$ outcomes to obtain this relative accuracy.
\end{theorem}

\begin{proof}
Keep singular and zero likelihood ratios separate, combining equal ratios. For the finite positive ratios $x_i=p_i/q_i$ in increasing order, consider only the nonsingular call
$C(t)=\sum_{i:x_i\in(0,\infty)}q_i(x_i-t)_+$.
A block of consecutive ratios with first and last values $a,b$ may be merged by summing its pairs if
\[
 (b-a)\sum_{\text{block}} q_i\le\eta C(b).
\]
Indeed, its contribution changes only for $t\in(a,b)$. The loss is nonnegative by convexity and at most the left side, while $C(t)\ge C(b)$. Only one block can matter at each threshold. A subdivision preserves the condition. Apply the same procedure in reverse orientation, then take the common refinement.

We bound the number of blocks at one compression, assuming all masses are multiples of $1/D$ with $\log(2D)=O(B+1)$. Leave the last ratio alone. For all other indices group consecutive points where both $C(x_i)$ and $R(x_i)=\sum_{x_j>x_i}q_j$ remain in fixed dyadic ranges $[c,2c)$ and $[r,2r)$. These two sequences are decreasing. Their positive entries are at least $D^{-2}$ and $D^{-1}$ respectively, giving $O(B+1)$ runs. Within a run the span is at most $2c/r$ by the slopes of $C$, and after the first point the total mass is at most $2r$. Isolate the first point. Divide the span into intervals of length at most $\sqrt\eta\,c/r$, and subdivide by mass at most $\sqrt\eta\,r$, keeping any heavier atoms alone. This needs $O(1/\sqrt\eta)$ blocks. Indeed the number of heavy atoms and spatial boundaries is of this order, and every two successive greedy mass groups between such breaks have combined mass above the limit. Every block now passes the test. Equivalently, greedily take the longest passing prefix throughout. Since subdivisions pass, this uses no more blocks than the construction.

Process one factor at a time, tensoring the current experiment with that factor and compressing at tolerance $\eta=\epsilon/n$. Tensoring with a new pair of laws $(p'_j,q'_j)$ transforms a testing curve into
\[
 \sum_{j:p'_j>0}p'_j H(tq'_j/p'_j).
\]
Hence uniform multiplicative loss accumulates by factors, giving at least $(1-\eta)^n\ge1-\epsilon$. This works in both orientations. All masses after each step are sums of product probabilities on disjoint outcomes, so the common denominator can be taken as the product of the original denominators. It has $O(B+1)$ bits. The list sizes, rational comparisons and additions are polynomially bounded. Keeping each merge table yields a sequential map from the input sequence to the compressed outcome.

For the divergence assertion subtract a supporting affine function at one from the convex generator with $f(1)=0$. On the finite union of original and compressed ratios, including zero and one, interpolate linearly on each side of one. Extend on the right at the recession slope if finite, and use zero slope on the unoccupied side adjacent to one when needed. The resulting nonnegative convex function is a nonnegative combination of $(x-t)_+$ for $t\ge1$ and $(t-x)_+$ for $0<t\le1$ by successive slope jumps. Their expectations with the usual singular terms are $H(t)$ and $tH_{\rm rev}(1/t)$. This proves the claim for finite convex generators, also allowing an infinite recession slope by passage to the limit. An infinite endpoint at zero is handled in the same way. The zero and singular atoms are preserved throughout.

Finally, take uniform $q_i$ and ratios at the midpoints of $m$ equal subintervals of $[1/2,3/2]$. They have mean one. On that interval the testing curve differs from $(3/2-t)^2/2$ by at most $1/m$ by coupling to the uniform law. Take $m\ge1/\epsilon$. A relative approximation is within $2\epsilon$ of the quadratic. On a linear piece of length $l$ compare the value at its midpoint with the average of its endpoint values. The quadratic discrepancy is $l^2/8$, hence $l^2/8\le4\epsilon$. A list of $k$ pairs has at most $k+1$ linear pieces, proving necessity.
\end{proof}


\begin{thebibliography}{9}
\bibitem{AKVZ} A.~Avital, A.~Kontorovich, R.~Vershynin and G.~Zou, \emph{Total variation distance between product distributions: an analytic proxy}, \href{https://arxiv.org/abs/2609.21049}{arXiv:2609.21049} (2026).
\bibitem{H} K.~He, D.~Myrisiotis, J.~Nie and Z.~Wan, \emph{Approximating the trace distance between product quantum states}, \href{https://arxiv.org/abs/2608.01841}{arXiv:2608.01841} (2026).
\bibitem{FLL} W. Feng, L. Liu and T. Liu, \emph{On deterministically approximating total variation distance}, \href{https://arxiv.org/abs/2309.14696}{arXiv:2309.14696}.
\bibitem{DG} V. Doroshenko, B. Ghazi, P. Kamath, R. Kumar and P. Manurangsi, \emph{Connect the dots: tighter discrete approximations of privacy loss distributions}, Proc. Privacy Enhancing Technologies (2022), \href{https://doi.org/10.56553/popets-2022-0122}{doi:10.56553/popets-2022-0122}.
\end{thebibliography}
\end{document}